\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{stix2}
\usepackage[width=6.25in,top=1.13in,bottom=1.08in,headheight=16pt,headsep=.2in]{geometry}
\usepackage{microtype,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksdepth=1]{hyperref}
\hypersetup{
  pdftitle={The Euclidean factor of the universal cover of a Kähler manifold with nonpositive holomorphic sectional curvature},
  pdfauthor={Wenjie Fu, Kefeng Liu, Mingwei Wang, Xiaokui Yang, and Liangdi Zhang},
  pdfkeywords={Euclidean factor, holomorphic sectional curvature, canonical bundle, Monge-Ampère equation}}
\fancypagestyle{plain}{\fancyhf{}\fancyhead[LE,RO]{\small\thepage}%
  }
\theoremstyle{definition}
\newtheorem{known}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\ddbar}{\sqrt{-1}\,\partial\bar\partial}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\HSC}{HSC}
\newcommand{\Id}{\mathrm{Id}}
\DeclareMathOperator{\im}{Im}

\title[The Euclidean factor of the universal cover]
  {The Euclidean factor of the universal cover\\
   of a K\"ahler manifold with nonpositive\\
   holomorphic sectional curvature}
\author{Wenjie Fu}
\address[Wenjie Fu]{Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{\href{mailto:fwj23@tsinghua.org.cn}{fwj23@tsinghua.org.cn}}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center,\newline
\hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:kefengliu@cqut.edu.cn}{kefengliu@cqut.edu.cn}}
\author{Mingwei Wang}
\address[Mingwei Wang]{Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{\href{mailto:wangmw26@mails.tsinghua.edu.cn}{wangmw26@mails.tsinghua.edu.cn}}
\author{Xiaokui Yang}
\address[Xiaokui Yang]{Department of Mathematical Sciences and\newline
\hspace*{\parindent}Yau Mathematical Sciences Center, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:xkyang@mail.tsinghua.edu.cn}{xkyang@mail.tsinghua.edu.cn}}
\author{Liangdi Zhang}
\address[Liangdi Zhang]{Mathematical Sciences Research Center,\newline
\hspace*{\parindent}Chongqing University of Technology, Chongqing 400054, China}
\email{\href{mailto:ldzhang91@163.com}{ldzhang91@163.com}}
\date{}

\begin{document}
\begin{abstract}
For a compact K\"ahler manifold with nonpositive holomorphic sectional
curvature, we prove that the complex codimension of the Euclidean
factor of its universal cover equals the numerical dimension of the
canonical bundle. We realize this number as the constant rank of
the nonpositive Ricci form of a K\"ahler metric. We also prove
smooth convergence of the Wu--Yau path and semiampleness of the
canonical bundle.
\end{abstract}
\maketitle
\thispagestyle{plain}

\section{Introduction}

Let $(M,\omega)$ be a compact connected K\"ahler manifold of complex
dimension $n\geq 1$. Wu and Yau~\cite{WY} proved the following
ampleness theorem.

\begin{known}\label{WYThm}
If $M$ is projective and the holomorphic sectional curvature of
$\omega$ is negative, then $K_M$ is ample.
\end{known}

Tosatti and Yang~\cite[Theorem~1.1]{TY} proved the following
nefness theorem.

\begin{known}\label{TYThm}
If the holomorphic sectional curvature of $\omega$ is nonpositive,
then $K_M$ is nef.
\end{known}

Tosatti and Yang~\cite[Corollary~1.2]{TY} deduced the ampleness of
$K_M$ in the negative case without the projectivity assumption.
See also Wu and Yau~\cite[Theorem~1]{WY2}.

Assume henceforth that the holomorphic sectional curvature
$\HSC(\omega)$ is nonpositive. Set $\alpha=2\pi c_1(K_M)$ and
denote the numerical dimension of $K_M$ by
\begin{equation}\label{eq:nu}
  \nu=\max\left\{j\in\{0,\ldots,n\}:
    \int_M\alpha^j\wedge[\omega]^{n-j}>0\right\}.
\end{equation}
On the universal cover of $(M,\omega)$, the complex structure
preserves parallel vector fields. Let $r$ be the complex dimension
of the Euclidean factor. The lifted Ricci form vanishes on this
factor. Since $-\Ric(\omega)$ represents $\alpha$, we have
\begin{equation}\label{eq:rank-bound}
    \nu\leq \max_{x\in M}\rank\Ric(\omega)_x\leq n-r .
\end{equation}
Our first result gives equality throughout \eqref{eq:rank-bound}.

\begin{theorem}\label{thm:main}
Let $(M,\omega)$ be a compact connected K\"ahler manifold with
$\HSC(\omega)\leq 0$. Its universal cover with the pullback metric
is holomorphically isometric to
\[
  (\C^{\,n-\nu},\omega_{\mathrm{flat}})\times (N,\omega_N),
\]
where $(N,\omega_N)$ is a complete simply connected K\"ahler manifold
of complex dimension $\nu$ without a Euclidean factor.
\end{theorem}

Thus the maximum rank of $\Ric(\omega)$ is $\nu$. We next realize
$\nu$ as the rank of a nonpositive Ricci form at every point.

\begin{theorem}\label{thm:main2}
Let $(M,\omega)$ be as in Theorem~\ref{thm:main}. There is a
K\"ahler metric $\omega'$ on $M$ such that
\[
   \Ric(\omega')\leq 0,\qquad \rank\Ric(\omega')=\nu
\]
everywhere on $M$.
\end{theorem}

When $\nu=n$, $-\Ric(\omega')$ is a K\"ahler form, so $K_M$ is ample.
When $\nu=0$, the total scalar curvature vanishes. The spherical
mean of the holomorphic sectional curvature is a positive multiple
of the scalar curvature. Thus $\HSC(\omega)\leq0$ forces
$\HSC(\omega)\equiv0$, and $(M,\omega)$ is flat by polarization.

Under the stronger assumption of nonpositive bisectional curvature,
Wu and Zheng~\cite{WZ} proved a splitting theorem for real analytic
metrics and Liu~\cite{Liu} treated smooth metrics. For projective
manifolds with nonpositive holomorphic sectional curvature,
Heier, Lu and Wong~\cite{HLW16} studied nef reduction and Heier,
Lu, Wong and Zheng~\cite{HLWZ} proved a splitting theorem.

In the compact K\"ahler case, our two theorems allow us to apply
Touzet's theorem~\cite{Touzet} to the Euclidean foliation.
We obtain compact leaves and prove that $K_M$ is semiample.
In particular, the Kodaira dimension equals the truly flat rank
as conjectured in~\cite{HLWZ}.

To prove the splitting, we use the Monge--Amp\`ere equation of
Wu and Yau~\cite{WY} and
Tosatti and Yang~\cite[(2.2)--(2.3)]{TY},
\begin{equation}\label{eq:pathMAt}
  \omega_t=-\Ric(\omega)+t\omega+\ddbar u_t>0,\qquad
  \omega_t^n=e^{u_t}\omega^n.
\end{equation}
Since $\alpha$ is nef, $\alpha+t[\omega]$ is K\"ahler for $t>0$.
By the Aubin--Yau theorem~\cite{Aubin,Yau}, \eqref{eq:pathMAt}
has a unique smooth solution. The volume equation gives
\begin{equation}\label{eq:pathRict}
  \Ric(\omega_t)=-\omega_t+t\omega.
\end{equation}

Let $g$ and $g_t$ be the metrics of $\omega$ and $\omega_t$,
respectively, and put $B_t=t g_t^{-1}g$. The Schwarz formula and
the volume polynomial give an integral identity involving the
variance of $\tr B_t$, a weighted norm of $\nabla B_t$ and a
curvature term. The variance estimate and Moser iteration give
two-sided bounds for the normalized volume density. The other
two terms yield a parallel projection of rank $n-\nu$ with flat image.

On the Euclidean factor $\omega_t$ is exactly $t\omega$.
On the complementary factor a second application of Moser
iteration gives a uniform lower bound for $\omega_t$.
Equation~\eqref{eq:pathRict} then gives Theorem~\ref{thm:main2}.

\section{An integral identity}\label{sec:schwarz}

Let $(M,\omega)$ be as in Theorem~\ref{thm:main} and put $k=n-\nu$.
The volume of $\omega_t$ is given by
\begin{equation}\label{eq:volume}
  V(t)=\int_M\omega_t^n
      =\sum_{j=0}^{\nu}\binom{n}{j}t^{n-j}
         \int_M\alpha^j\wedge[\omega]^{n-j}
      =t^k a(t).
\end{equation}
By nefness and \eqref{eq:nu}, $a(t)$ has nonnegative coefficients and
$a(0)>0$. Set
\begin{equation}\label{eq:normal}
  v_t=u_t-k\log t,\qquad
  d\mu_t=\frac{\omega_t^n}{V(t)}
        =\frac{e^{v_t}}{a(t)}\,\omega^n.
\end{equation}
The endomorphism $B_t$ of $T^{1,0}M$ is positive and $g$-Hermitian.
Write $s_t=\tr B_t$. Its mean is
\begin{equation}\label{eq:mean}
  m_t=\int_M s_t\,d\mu_t
      =\frac{nt}{V(t)}\int_M\omega\wedge\omega_t^{n-1}
      =\frac{tV'(t)}{V(t)}=k+\frac{ta'(t)}{a(t)}.
\end{equation}

Let $\nabla$ and $R^\omega$ be the Chern connection and curvature
tensor of $g$, with $\HSC(\omega)(v)=R^\omega(v,\bar v,v,\bar v)/|v|_g^4$
for $v\ne0$. For a nonnegative $g$-Hermitian endomorphism $B$,
choose a $g$-unitary eigenframe $Be_i=\lambda_i e_i$ and set
\begin{equation}\label{eq:curvature}
  Q_\omega(B)=-\sum_{i,j}R^\omega_{i\bar i j\bar j}\lambda_i\lambda_j .
\end{equation}
We use the averaging argument of Royden~\cite{Royden}.
Let $d\sigma$ be the normalized surface measure on the unit sphere
in $\C^n$ and put $Z=B^{1/2}\xi$. By unitary invariance,
\[
 \int \xi_i\bar\xi_j\xi_\ell\bar\xi_m\,d\sigma(\xi)
   =\frac{\delta_{ij}\delta_{\ell m}+\delta_{im}\delta_{\ell j}}{n(n+1)}.
\]
Indeed, polarize $\int|\langle \xi,w\rangle|^4\,d\sigma=c|w|^4$
and take the double trace. By the K\"ahler symmetries,
\[
  -\frac{2Q_\omega(B)}{n(n+1)}
   =\int R^\omega(Z,\bar Z,Z,\bar Z)\,d\sigma(\xi)\leq 0.
\]
The integrand is continuous and nonpositive. Since every nonzero
vector in $\im B$ is a positive multiple of some $Z$, we have
\begin{equation}\label{eq:equality}
  Q_\omega(B)=0\quad\Longleftrightarrow\quad
  R^\omega(v,\bar v,v,\bar v)=0\quad\text{for all }v\in\im B.
\end{equation}

In a $g$-unitary frame in which $g_t=\operatorname{diag}(d_1,\ldots,d_n)$,
put
\begin{equation}\label{eq:Wt}
  W_t=\sum_{i,j,\ell}\frac{d_j}{d_i}
              \left|(\nabla_i B_t)_j{}^\ell\right|^2.
\end{equation}
Below $C$ denotes a uniform constant depending only on $(M,\omega)$.

\begin{lemma}\label{lem:energy}
For $0<t\leq 1$, we have
\begin{equation}\label{eq:energy}
  \int_M(s_t-m_t)^2\,d\mu_t
  +\frac1t\int_M\bigl(W_t+Q_\omega(B_t)\bigr)\,d\mu_t
  =t m_t'\leq Ct.
\end{equation}
\end{lemma}

\begin{proof}
Write $\Delta_t f=\tr_{\omega_t}(\ddbar f)$. We identify a real
$(1,1)$-form with its Hermitian matrix in contractions.
Let $A=\nabla-\nabla^{g_t}$. Differentiating
$g_t(B_t\cdot,\cdot)=tg(\cdot,\cdot)$ in a $(1,0)$ direction gives
$\nabla_i B_t=A_i B_t$. Thus in the frame of \eqref{eq:Wt},
\[
  (\nabla_i B_t)_j{}^\ell=\frac{t}{d_j}A_{ij}^{\ell},\qquad
  W_t=t^2\sum_{i,j,\ell}\frac{|A_{ij}^{\ell}|^2}{d_i d_j}.
\]
Applying the Schwarz formula of Yang and
Zheng~\cite{YZ} to the identity map
$(M,\omega_t)\to(M,\omega)$, we have
\[
 \Delta_t\tr_{\omega_t}\omega
  =\sum_{i,j,\ell}\frac{|A_{ij}^{\ell}|^2}{d_i d_j}
    +\sum_i\frac{\Ric(\omega_t)_{i\bar i}}{d_i^2}
    -\sum_{i,j}\frac{R^\omega_{i\bar i j\bar j}}{d_i d_j}.
\]
Multiplying by $t$ and using \eqref{eq:pathRict}, we obtain
\begin{equation}\label{eq:schwarz}
  \Delta_t s_t=\frac{W_t+Q_\omega(B_t)}{t}
                 +\tr(B_t^2)-s_t.
\end{equation}

On the other hand, $[\omega_{t+h}]=[\omega_t]+h[\omega]$ for
$t+h>0$. Thus
\begin{equation}\label{eq:det}
  \frac{V(t+h)}{V(t)}
    =\frac{1}{V(t)}\int_M(\omega_t+h\omega)^n
    =\int_M\det\left(\Id+\frac ht B_t\right)d\mu_t .
\end{equation}
Differentiating twice at $h=0$ gives
\[
  \frac{t^2 V''(t)}{V(t)}
   =\int_M\bigl(s_t^2-\tr(B_t^2)\bigr)\,d\mu_t .
\]
It follows from \eqref{eq:mean} that
\[
  t m_t'=m_t+\frac{t^2 V''(t)}{V(t)}-m_t^2
   =\int_M(s_t-m_t)^2\,d\mu_t
     +\int_M\bigl(s_t-\tr(B_t^2)\bigr)\,d\mu_t .
\]
Integrating \eqref{eq:schwarz} gives the identity in
\eqref{eq:energy}. The estimate follows since $m_t$ extends
smoothly to $t=0$ by \eqref{eq:mean}.
\end{proof}

\section{The normalized volume density}\label{sec:density}

By \eqref{eq:schwarz} and the Cauchy--Schwarz inequality,
\[
  \Delta_t s_t\geq\tr(B_t^2)-s_t\geq\frac{s_t}{n}(s_t-n).
\]
Applying the maximum principle to $s_t$, we obtain
\begin{equation}\label{eq:lower}
  0<s_t\leq n,\qquad 0<B_t\leq n\Id,\qquad
  \omega_t\geq\frac tn\,\omega .
\end{equation}

For $0<t\leq1$, we have
$\ddbar v_t=\omega_t+\Ric(\omega)-t\omega\geq-C\omega$.
Cover $M$ by finitely many coordinate balls whose doubles are
contained in the same charts. On each doubled ball $v_t+C|z|^2$
is plurisubharmonic for $C$ sufficiently large. The submean
inequality for its exponential gives
\begin{equation}\label{eq:upper}
   \sup_M e^{v_t}\leq C\int_M e^{v_t}\omega^n=C a(t)\leq C.
\end{equation}
To bound $e^{v_t}$ from below, we use the following form of Moser
iteration. We write $\|\cdot\|_p$ for the $L^p(d\mu_t)$ norm.

\begin{lemma}\label{lem:moser}
Fix $2n<p<\infty$ and $0<t\leq1$. Let $u\in C^\infty(M)$ and
$f\in L^p(d\mu_t)$ be real valued. If $\Delta_t u\geq-u-f$
almost everywhere on $\{u>0\}$, then
\begin{equation}\label{eq:moser}
   \|u_+\|_\infty\leq C_p\bigl(\|u_+\|_1+\|f_+\|_p\bigr),
   \qquad u_+=\max\{u,0\}.
\end{equation}
Here $C_p$ is independent of $t$.
\end{lemma}

\begin{proof}
The class $[\omega_t]$ has a representative $-\Ric(\omega)+t\omega
\leq C\omega$. By \eqref{eq:normal} and \eqref{eq:upper}, the density
of $d\mu_t$ relative to $\omega^n/\int_M\omega^n$ has a uniform
$L^\infty$ bound and hence a uniform $L^2$ bound.

We apply the Sobolev inequality of Guedj and
T\^o~\cite[Definition~1.6 and Theorem~2.6(1)]{GT} to the product
family with fixed fiber $(M,\omega_t)$ and reference form $\omega$.
With $q=2n/(2n-1)$, bounding the mean by $\|w\|_2$ gives
\begin{equation}\label{eq:sobolev}
   \|w\|_{2q}^2\leq C\int_M
     \bigl(|\partial w|_{\omega_t}^2+w^2\bigr)\,d\mu_t .
\end{equation}

Set $L=\|f_+\|_p+\varepsilon$, $w=u_++L$ and
$p'=p/(p-1)$, where $\varepsilon>0$. For $\ell\geq2$, testing the
inequality against $w^{\ell-1}-L^{\ell-1}$ gives
\[
 \frac{4(\ell-1)}{\ell^2}\int_M|\partial w^{\ell/2}|_{\omega_t}^2\,d\mu_t
 \leq\int_M\left(1+\frac{f_+}{L}\right)w^\ell\,d\mu_t
 \leq 2\|w\|_{\ell p'}^\ell .
\]
The test function is Lipschitz and vanishes on $\{u\leq0\}$.
Applying \eqref{eq:sobolev} to $w^{\ell/2}$, we obtain
\[
   \|w\|_{\ell q}\leq (C\ell)^{1/\ell}\|w\|_{\ell p'}.
\]
Since $p'<q$, iteration with $\ell_j=2(q/p')^j$ gives
\[
  \|w\|_\infty
   \leq\left(\prod_{j=0}^\infty(C\ell_j)^{1/\ell_j}\right)\|w\|_{2p'}
   \leq C_p\|w\|_{2p'} .
\]
The product converges since $\ell_j$ grows geometrically.
To pass to the $L^1$ norm, observe that
\[
  \|w\|_\infty^{2p'}\leq C_p^{2p'}\|w\|_{2p'}^{2p'}
    \leq C_p^{2p'}\|w\|_\infty^{2p'-1}\|w\|_1 .
\]
Divide by $\|w\|_\infty^{2p'-1}$ and use
$\|w\|_1=\|u_+\|_1+L$. Letting $\varepsilon\downarrow0$
gives \eqref{eq:moser}.
\end{proof}

\begin{proposition}\label{prop:density}
For $0<t\leq1$, we have
\begin{equation}\label{eq:density}
    C^{-1}\omega^n\leq d\mu_t\leq C\omega^n .
\end{equation}
\end{proposition}

\begin{proof}
Since $1-\Delta_t$ is invertible, $v_t$ depends smoothly on $t>0$
by the implicit function theorem. Differentiating
$\omega_t^n=t^k e^{v_t}\omega^n$ gives
\begin{equation}\label{eq:variation}
  (1-\Delta_t)b_t=G_t,\qquad
  b_t=t\frac{dv_t}{dt},\quad G_t=s_t-k .
\end{equation}
By \eqref{eq:mean} and Lemma~\ref{lem:energy},
\[
  \|G_t\|_2^2=\|s_t-m_t\|_2^2+(m_t-k)^2\leq Ct .
\]
As $|G_t|\leq n$ by \eqref{eq:lower}, we have
$\|G_t\|_p^p\leq n^{p-2}\|G_t\|_2^2\leq Ct$ for $p=2(n+1)$.
Testing \eqref{eq:variation} against $b_t$ gives
\[
  \|b_t\|_2^2+\int_M|\partial b_t|_{\omega_t}^2\,d\mu_t
    =\int_M b_t G_t\,d\mu_t
    \leq\|b_t\|_2\|G_t\|_2 .
\]
Thus $\|b_t\|_1\leq\|b_t\|_2\leq Ct^{1/2}$.
Applying Lemma~\ref{lem:moser} to $(b_t,G_t)$ and $(-b_t,-G_t)$
yields $\|b_t\|_\infty\leq C(t^{1/2}+t^{1/p})\leq Ct^{1/p}$. Hence
\[
  \|v_t-v_1\|_\infty\leq\int_t^1\|b_s\|_\infty\,\frac{ds}{s}
     \leq C\int_0^1 s^{1/p-1}\,ds\leq C .
\]
Since $v_1$ is smooth and $a(0)>0$, \eqref{eq:normal} gives
\eqref{eq:density}.
\end{proof}

\section{The parallel projection and the Euclidean factor}\label{sec:projection}

\begin{lemma}\label{prop:B-limit}
There is a sequence $t_j\downarrow0$ such that $B_{t_j}$ converges
strongly in $W^{1,1}(M,g)$ and almost everywhere to a parallel
$g$-orthogonal projection $P$ of rank $k$.
\end{lemma}

\begin{proof}
Set $D_t=\tr_\omega\omega_t$. In the frame of \eqref{eq:Wt},
$t/n\leq d_i\leq D_t$ by \eqref{eq:lower}. Since $B_t$ is
$g$-Hermitian, the two components of $\nabla B_t$ have the same norm.
Thus
\[
  |\nabla B_t|_g^2=2|\nabla^{1,0}B_t|_g^2
     \leq \frac{2nD_t}{t} W_t .
\]
By \eqref{eq:energy}, \eqref{eq:density} and the Cauchy--Schwarz
inequality,
\begin{equation}\label{eq:gradient}
  \left(\int_M|\nabla B_t|_g\,\omega^n\right)^2
    \leq\frac{2n}{t}\left(\int_M D_t\,\omega^n\right)
                     \left(\int_M W_t\,\omega^n\right)\leq Ct .
\end{equation}
Here we used
\[
   \int_M D_t\,\omega^n
     = n\int_M(\alpha+t[\omega])\wedge[\omega]^{n-1}\leq C .
\]

By \eqref{eq:lower}, \eqref{eq:gradient} and the compact embedding
$W^{1,1}\Subset L^1$, a subsequence $B_{t_j}$ converges in $L^1$
and almost everywhere to a nonnegative $g$-Hermitian endomorphism
$P$. Since $\nabla B_{t_j}\to0$ in $L^1$, we have $\nabla P=0$ in
the sense of distributions. Elliptic regularity for $\nabla^*\nabla$
shows that $P$ is smooth. The convergence is therefore strong in
$W^{1,1}$.

For fixed $z\geq0$, $\det(\Id+zP)$ is constant by parallelism.
The determinant is Lipschitz on bounded sets. Hence
\eqref{eq:lower} and \eqref{eq:density} give
\[
 \left|\int_M\det(\Id+zB_{t_j})\,d\mu_{t_j}-\det(\Id+zP)\right|
 \leq C_z\int_M|B_{t_j}-P|_g\,\omega^n\longrightarrow0 .
\]
Taking $h=zt_j$ in \eqref{eq:det} and using \eqref{eq:volume}, we obtain
\begin{equation}\label{eq:characteristic}
  \det(\Id+zP)
    =\lim_{j\to\infty}\frac{V((1+z)t_j)}{V(t_j)}=(1+z)^k .
\end{equation}
Since $P$ is Hermitian, \eqref{eq:characteristic} shows that
$P$ is an orthogonal projection of rank $k$.
\end{proof}

\begin{proposition}\label{prop:VBsplit}
There is a parallel orthogonal splitting into holomorphic subbundles
\[
    T^{1,0}M=E\oplus F,\qquad \rank E=k,\qquad \rank F=\nu .
\]
The induced connection on $E$ is flat.
\end{proposition}

\begin{proof}
Let $P$ be the projection in Lemma~\ref{prop:B-limit} and put
$E=\im P$, $F=\ker P$. Since $P$ is parallel, it suffices
to prove the flatness of $E$. By \eqref{eq:energy} and
\eqref{eq:density},
\[
    0\leq\int_M Q_\omega(B_{t_j})\,\omega^n\leq Ct_j^2 .
\]
It follows from \eqref{eq:lower} and dominated convergence that
$\int_M Q_\omega(P)\,\omega^n=0$. Hence $Q_\omega(P)=0$ everywhere.
By \eqref{eq:equality} and polarization, $R^\omega$ vanishes when
all four entries lie in $E$.

The curvature endomorphisms commute with $P$. Thus a curvature
component vanishes if its last two entries belong to different
summands. By the K\"ahler symmetries, all mixed components vanish.
This proves the flatness of $E$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The lifted metric on the universal cover is complete. By
Proposition~\ref{prop:VBsplit}, the real distributions underlying
the lifts of $E$ and $F$ are orthogonal, parallel and invariant
under the complex structure $J$. Since $\nabla J=0$, the de Rham
decomposition~\cite{deRham} is holomorphic~\cite[Chapter~4]{Ballmann}.
The first factor is complete, simply connected and flat. Hence
\[
  (\widetilde M,\widetilde\omega)\simeq
     (\C^k,\omega_{\mathrm{flat}})\times (N,\omega_N).
\]
The full Euclidean factor has complex dimension $r\geq k$.
By \eqref{eq:rank-bound}, $r\leq n-\nu=k$. Thus $N$ has no
Euclidean factor.
\end{proof}

The truly flat rank $r_{\mathrm{tf}}^-$ of Heier, Lu, Wong and
Zheng~\cite{HLWZ} is the maximum complex codimension of the kernel
of $R^\omega_x$ in its first argument. Since
$E_x\subseteq\ker R^\omega_x\subseteq\ker\Ric(\omega)_x$, we obtain
\begin{equation}\label{eq:truly-flat}
   \nu\leq\max_{x\in M}\rank\Ric(\omega)_x
     \leq r_{\mathrm{tf}}^-\leq n-k=\nu .
\end{equation}

\section{The Wu--Yau path and the Euclidean leaves}\label{sec:ricci}

Denote by $\omega_E$ and $\omega_F$ the restrictions of $\omega$
to $E$ and $F$, extended by zero on the complementary summands.
Both forms are parallel and hence closed. We have
$\omega=\omega_E+\omega_F$.

\begin{proposition}\label{prop:splitomegat}
For every $t>0$,
\begin{equation}\label{eq:block}
   \omega_t=t\omega_E+\omega_{t,F},
\end{equation}
where $\omega_{t,F}$ is the restriction of $\omega_t$ to $F$,
extended by zero on $E$. Moreover, for $0<t\leq1$,
\begin{equation}\label{eq:comparability}
   C^{-1}\omega_F\leq\omega_{t,F}\leq C\omega_F .
\end{equation}
\end{proposition}

\begin{proof}
Suppose $k>0$. Let $X$ maximize $du_t(X)$ on the unit sphere
bundle of the real distribution underlying $E$. By flatness we
can extend $X$ locally to a parallel unit vector field. Its local
flow preserves the complex structure, $\omega$ and $\Ric(\omega)$.
Pulling back \eqref{eq:pathMAt} by this flow and differentiating
the logarithm of the volume equation, we obtain
\begin{equation}\label{eq:flow}
   \Delta_t(Xu_t)=Xu_t .
\end{equation}
At the chosen point $Xu_t$ has a local maximum, so \eqref{eq:flow}
gives $Xu_t\leq0$. Replacing each unit vector by its negative
shows that $du_t$ vanishes along $E$. For any local holomorphic
section $U$ of $E$,
\begin{equation}\label{eq:mixed}
  (\partial\bar\partial u_t)(U,\cdot)
      =\bar\partial\bigl((\partial u_t)(U)\bigr)=0 .
\end{equation}
Since $\Ric(\omega)$ also vanishes whenever one argument lies in
$E$, \eqref{eq:pathMAt} gives \eqref{eq:block}. For $k=0$ the
identity is immediate.

It remains to prove \eqref{eq:comparability} for $\nu>0$.
By \eqref{eq:block}, $B_t|_E=\Id_E$, so the function $G_t$
in \eqref{eq:variation} satisfies
\[
   G_t=s_t-k=t\tr_{\omega_t}\omega_F>0,\qquad
   \tr(B_t^2)\geq k.
\]
It follows from \eqref{eq:schwarz} and \eqref{eq:mean} that
\begin{equation}\label{eq:gest}
   \Delta_t G_t\geq-G_t,\qquad
   \int_M G_t\,d\mu_t=m_t-k=\frac{ta'(t)}{a(t)}\leq Ct.
\end{equation}
By \eqref{eq:gest} and Lemma~\ref{lem:moser} with $f=0$, $\sup_M G_t\leq Ct$.
Choose the frame of \eqref{eq:Wt} so that $e_{k+1},\ldots,e_n$
span $F$. Then
\[
  \sum_{j=k+1}^n d_j^{-1}=\frac{G_t}{t}\leq C,\qquad
  \prod_{j=k+1}^n d_j=\frac{\omega_t^n}{t^k\omega^n}
      =e^{v_t}\leq C .
\]
For $j>k$ the sum bounds $d_j$ from below and the product then
bounds $d_j$ from above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main2}]
By \eqref{eq:pathRict} and Proposition~\ref{prop:splitomegat},
\begin{equation}\label{eq:ricrank}
   \Ric(\omega_t)=t\omega_F-\omega_{t,F}
             \leq (t-C^{-1})\omega_F,\qquad 0<t\leq1 .
\end{equation}
For all sufficiently small $t>0$, this form vanishes on $E$ and
is negative definite on $F$. Thus we may take $\omega'=\omega_t$.
\end{proof}

At a maximum of $u_t$, \eqref{eq:pathMAt} and \eqref{eq:pathRict}
give $\Ric(\omega)\leq\Ric(\omega_t)$. By \eqref{eq:ricrank}, the
original Ricci form has $\nu$ negative eigenvalues on a nonempty open set.

To remove the degeneracy in \eqref{eq:block}, set
\begin{equation}\label{eq:eta}
   \eta_t=\omega_t+(1-t)\omega_E=\omega_E+\omega_{t,F}.
\end{equation}

\begin{corollary}\label{cor:limit}
The normalized potential $v_t$ and the forms $\omega_t$ extend
real analytically across $t=0$ in each fixed H\"older norm.
The limit $\omega_0$ is semipositive with kernel $E$ and is
independent of the initial metric among K\"ahler metrics with
nonpositive holomorphic sectional curvature.
\end{corollary}

\begin{proof}
By \eqref{eq:block} and \eqref{eq:eta}, $\eta_t^n=t^{-k}\omega_t^n$.
Thus \eqref{eq:pathMAt} and \eqref{eq:normal} give
\begin{equation}\label{eq:regular}
   \eta_t=-\Ric(\omega)+\omega_E+t\omega_F+\ddbar v_t,\qquad
   \eta_t^n=e^{v_t}\omega^n .
\end{equation}
For small $s>0$, \eqref{eq:comparability} gives
$\eta_s-s\omega_F\geq\omega_E+(C^{-1}-s)\omega_F>0$.
Thus $\alpha+[\omega_E]$ is K\"ahler. The Aubin--Yau theorem
gives a unique solution $(\eta_0,v_0)$ of \eqref{eq:regular} at zero.

The logarithmic equation is analytic near $(0,v_0)$ and its
linearization $\Delta_{\eta_0}-1$ is an isomorphism from
$C^{\ell+2,\beta}$ to $C^{\ell,\beta}$ for $\ell\geq0$ and
$0<\beta<1$. The analytic implicit function theorem and uniqueness
give the extension. By \eqref{eq:eta} and \eqref{eq:regular},
\begin{equation}\label{eq:endpoint}
  \omega_0=\eta_0-\omega_E=-\Ric(\eta_0)\geq0,\qquad
  \ker\omega_0=E .
\end{equation}

Let $\widehat\omega_0$ be the limit for a second such metric.
If $k>0$, both limits represent $\alpha$, so
\[
  \int_M(\omega_0+\widehat\omega_0)^{\nu+1}\wedge\omega^{k-1}=0 .
\]
By semipositivity their sum has rank at most $\nu$. Its kernel
is the intersection of the two kernels, which therefore agree.
For $k=0$ both kernels are trivial.

Set $\eta=\omega_E+\widehat\omega_0$. This is a K\"ahler form.
The ratio $\eta^n/\widehat\eta_0^n$ equals the ratio of the two
induced metrics on $\det E$, since $\widehat\omega_0$ annihilates
$E$. Both determinant metrics are flat, so the logarithm of
their ratio is pluriharmonic and hence constant.
Thus $\Ric(\eta)=-\widehat\omega_0$.
Taking $v=\log(\eta^n/\omega^n)$ gives
$\ddbar v=\Ric(\omega)+\widehat\omega_0$.
Hence $(\eta,v)$ solves \eqref{eq:regular} at zero, and uniqueness
gives $\widehat\omega_0=\omega_0$.
\end{proof}

We apply Touzet's theorem to the regular holomorphic foliation
tangent to $E$. Its leaves are the Euclidean leaves of $(M,\omega)$.

\begin{corollary}\label{cor:bundle}
The Euclidean leaves are compact. On a finite \'etale cover they
are the fibers of a flat holomorphic torus bundle over a compact
K\"ahler manifold with ample canonical bundle. Moreover, $K_M$
is semiample.
\end{corollary}

\begin{proof}
Assume $0<\nu<n$. The foliation has codimension $\nu$ and
$c_1(E)=0$ in real cohomology by Proposition~\ref{prop:VBsplit}.
Its normal bundle has first Chern class
$c_1(M)=-[\omega_0]/(2\pi)$, with $c_1(M)^\nu\ne0$.
By Touzet~\cite[Theorem~1.3 and Remark~4.6]{Touzet}, the leaves
are compact and on a finite \'etale cover $\pi:M'\to M$ they
give a holomorphic fibration
\begin{equation}\label{eq:torus}
     f:M'\longrightarrow Y,\qquad \ker df=\pi^*E .
\end{equation}
The fibers are products of a torus and a compact simply connected
Ricci-flat factor. Since each fiber is flat, the inclusion of
the latter factor lifts holomorphically to $\C^k$ and is constant.
Hence $f$ is a principal torus bundle.

The generators of the torus action are holomorphic sections of
the flat bundle $\pi^*E$, hence parallel by Bochner's formula.
The action preserves $\pi^*F$, so horizontal sections give local
isometric products with locally constant translations on overlaps.

The closed form $\pi^*\omega_0$ annihilates the vertical directions.
By Cartan's formula and connectedness of the fibers it descends
to a K\"ahler form $\theta$ on $Y$. In the product charts
$\pi^*\eta_0=\pi^*\omega_E+f^*\theta$, so \eqref{eq:endpoint} gives
\begin{equation}\label{eq:baseKE}
    f^*\Ric(\theta)=\pi^*\Ric(\eta_0)=-f^*\theta .
\end{equation}
Hence $K_Y$ is ample. The torus action trivializes the vertical
tangent bundle, giving $\pi^*K_M\simeq f^*K_Y$.

For $\nu=n$ use the identity maps and Theorem~\ref{thm:main2}.
For $\nu=0$ use a finite torus cover~\cite{Charlap} and take
$Y$ to be a point. In all cases $\pi^*K_M^m$ is globally generated
for some $m>0$. Given $x\in M$, choose a section nonzero at every point of
$\pi^{-1}(x)$ by avoiding finitely many proper hyperplanes.
Its product over the sheets is a section of $K_M^{m\deg\pi}$
nonzero at $x$. Thus $K_M$ is semiample.
\end{proof}

By Corollary~\ref{cor:bundle}, a sufficiently divisible multiple
of $K_M$ defines a morphism. The pullback of the Fubini--Study
form represents a positive multiple of $\alpha$ and has maximum
rank $\kappa(M)$. Its powers are nonzero in cohomology precisely
up to this rank, by semipositivity. Hence \eqref{eq:truly-flat} gives
\begin{equation}\label{eq:rankfinal}
    \kappa(M)=\nu=r_{\mathrm{tf}}^- .
\end{equation}
In particular, if $r_{\mathrm{tf}}^-=n$, then $K_M$ is ample by
Theorem~\ref{thm:main2}.

If $M$ is projective, the morphism with connected fibers in the
Stein factorization contracts precisely the curves of $K_M$-degree
zero. It is the nef reduction~\cite{Nef}, so the nef dimension
of $K_M$ also equals $\nu$.

\medskip
\noindent\textbf{Declaration of AI use.}
OpenAI Codex assisted with manuscript preparation, parts of the
proofs and reference checks.

\end{document}